\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,needspace}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering]{geometry}
\usepackage[expansion=false]{microtype}

\usepackage{xcolor,tikz,listings}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage{xurl}
\definecolor{ink}{HTML}{16394C}
\definecolor{ocean}{HTML}{036B76}
\definecolor{rust}{HTML}{983E1E}
\definecolor{slate}{HTML}{495766}
\usepackage[pdfencoding=auto,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ocean]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Ce Shen},pdftitle={Exact Robust Capacity for Top-k Expert Routing with lean-moe-routing},
  pdfkeywords={mixture of experts, robust optimization, top-k selection, verified dispatch, Lean 4}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\code}[1]{{\small\ttfamily\detokenize{#1}}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\githome}{https://github.com/shencebebetterme}
\tikzset{box/.style={draw=ink,rounded corners=1pt,fill=ink!3,align=center,
  inner sep=5pt,font=\small},arr/.style={-{Stealth[length=4.4pt]},semithick,ink}}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}\Large\bfseries\@title\par\end{center}}
\renewcommand{\@setauthors}{%
  \begingroup\centering\normalfont
  \vskip 1em
  {\small\scshape\authors\par}\vskip .35em
  \footnotesize
  \def\address##1##2{##2\par}%
  \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}%
  \addresses
  \endgroup
  \global\let\addresses\@empty}
\makeatother
\title[Robust capacity with lean-moe-routing]{Exact Robust Capacity for Top-$k$ Expert Routing\\with \texttt{lean-moe-routing}}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 30, 2026}
\keywords{mixture of experts, robust optimization, top-k selection, verified dispatch, Lean 4}
\newcommand{\src}[2]{\href{\githome/lean-moe-routing/blob/1dfb99c121947d89104201c2a5a2b1c347bb621e/Moe/#1.lean}{\code{#2}}}
\newcommand{\Top}{\operatorname{Top}}

\newcommand{\capr}{C^\star}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}

\subjclass[2020]{Primary 90C27. Secondary 68T07, 68V20}
\begin{document}
\begin{abstract}
The Lean 4 library \texttt{lean-moe-routing} connects a top-$k$ rule
to individual jobs, dispatch grids and worker outputs. We use its
lossless dispatch criterion to size a padded mixture-of-experts layer
before the final scores are known. We determine the smallest
width that suffices for every admissible integer score matrix when no
selected job may be dropped or reassigned. The uncertainty consists of
one vector of expert biases shared across tokens and a budget on the sum
of tokenwise maximum errors. A single nominal cutoff per token gives the
cost of admitting any expert, including at ties. The least cost of
overloading one expert is a prefix sum of its sorted admission costs.
We prove in Lean 4 that the resulting test is equivalent to the existence
of an accepted physical dispatch for every allowed realization.
We also show how to condition this calculation on previously observed
selections. One extremal potential per expert simultaneously realizes
all its possible admissions on new rows at any given private error.
On public score vectors, the
old comparisons reduce the sum of required widths from 1,568 to 1,294
across 49 groups at a fixed bias radius and zero private budget.
The Lean checker verifies 12,544 conditional loads and 401,408
individual admission prices.
\end{abstract}
\maketitle

\section{Planning for a moving boundary}

Two tokens have scores $(2,0)$ and $(0,2)$. Each selects one expert,
breaking ties by smaller index. One slot at each expert suffices. Add
the same vector $(1,-1)$ to both rows. Both tokens now go to expert
zero. Changing the sign of the vector does not symmetrically overload
expert one. The first row becomes $(1,1)$ and expert zero keeps it.

This example distinguishes three questions. Will the selected set
change? Can the changed jobs still be packed into the available slots?
If they fit, does a particular worker layout execute the jobs it received?
The first asks about the boundary between two ranks, the second about
the number of tokens that can cross that boundary together, and the
third about the identities and values carried by the layout.

Sparse expert layers~\cite{shazeer,gshard,switch} use a small number of
experts per token. A padded implementation assigns a common width to the
rows of a dispatch array. A width based on average demand can be
inadequate even when the total space is sufficient. We study a fixed
batch and a dispatcher that preserves every selected token--expert pair.
This setting applies when scores are known approximately before a buffer
must be sized. Any numerical error bounds must be supplied by the caller.

We present \href{\githome/lean-moe-routing/tree/1dfb99c121947d89104201c2a5a2b1c347bb621e}{\texttt{lean-moe-routing}},
a Lean 4~\cite{lean} library for integer routing, dispatch and combination.
A caller can use its width bound before running a router and its trace
checker after running one. These operations share the same notion of a
job. The library computes the worst load for independent coordinate
errors in a box. We extend it to a common vector of expert
biases and a budget shared by all tokens. We give a closed form for the
cost of making a specified expert enter a token's selection. One sort
per token suffices to price all candidates. A second family of sorts,
one per expert, then answers the capacity question for any budget.
The accompanying file \code{anc/Budget.lean} proves the exact equivalence
to feasible dispatch. The driver checks a proposed minimum.
We test the result by exhaustive enumeration, controlled runtime
experiments and a replay of public score arrays. Finally, we invert the
question. For given scores and observed selections, we use path
certificates to decide whether any shared bias can explain the data.
The same comparison graph lets us size a new dispatch while retaining
\emph{every} bias consistent with the old observations.

\section{Scores, jobs and slots}\label{sec:jobs}

There are $T$ tokens and $E$ experts indexed from zero. Each token
$t$ has integer scores $s_t=(s_{te})_{0\le e<E}$. We order experts by
decreasing score, then increasing index. Thus $i$ precedes or equals $j$
in row $s$ when
\[
 i\preceq_s j
 \quad\Longleftrightarrow\quad
 s_i>s_j\quad\text{or}\quad(s_i=s_j\ \text{and}\ i\le j).
\]
Let $\Top_k(s)$ denote the first $k$ indices in this order,
$0\le k\le E$. Each occurs at most once. We use both the ordered list
and its underlying set, and distinguish the two when ranking changes.
The order agrees with largest, sorted ONNX \texttt{TopK} for these
scores~\cite{onnx}. The development uses insertion sort for structural
reasoning and proves it equal to the merge sort used in compiled code
(\src{Ranking}{arrange_eq_fast}).

For a matrix $Y$ of realized scores, let
\[
 L_e(Y)=\#\{t:e\in\Top_k(y_t)\}.
\]
The origin of a job is $(t,r)$, where $0\le r<k$ is its logical rank
within the selected list. Its destination is the expert at that rank.
A grid $G$ has $E$ rows of width $C$ with each slot either empty or
an origin. On decoding, a live slot is tagged with its \emph{physical}
row number. The Boolean check $\mathcal D(Y,C,G)$ accepts precisely
when the grid has the right shape and the decoded jobs form a permutation
of the logical jobs, with tags included. Holes and arbitrary orders inside
each row are allowed.

\begin{proposition}[Lossless dispatch]\label{prop:loss}
For each $Y$ there is an accepted grid of width $C$ if and only if
$L_e(Y)\le C$ for every $e$.
\end{proposition}
\begin{proof}
The permutation preserves the size of each expert bucket. At most $C$
live slots decode from its row. Conversely, put each bucket into its own
row in token and rank order and fill the remaining positions with empty
slots. This realizes the required permutation.
\end{proof}

The library proves \src{Capacity}{feasible} using
\src{Capacity}{check_fits} in the first direction and the canonical
packing in the other. The identity
\src{RobustCapacity}{demand} replaces a count of dispatched jobs by a
count of selecting tokens. It uses absence of duplicates in a token's
list. Counting tokens would give the wrong result for selection with
replacement.

For an uncertainty set $\mathcal U(S)$ the desired proposition is
\begin{equation}\label{eq:quant}
 \forall Y\in\mathcal U(S)\quad\exists G\quad \mathcal D(Y,C,G).
\end{equation}
Only the width is fixed in advance. The grid may depend on $Y$.
Fixing one grid before seeing $Y$ would force its decoded jobs, including
their ranks, to serve every possible selection. Even a permutation within
an unchanged top-$k$ set could violate that requirement.

\subsection{Using the routing library}\label{sec:routeclient}
The library keeps the dimensions explicit. A \code{Matrix} is a list of
integer lists, so the same interface accepts rows read from a trace or
constructed in a proof. A \code{Selection} lists the expert indices for
each token. The map \src{Dispatch}{jobs} turns these lists into expert
and origin pairs. In a \code{Grid} the expert tag is implicit, and an
\code{Option Origin} distinguishes an empty slot from token zero at rank
zero. Encoding the tag twice would allow a producer to claim the right
expert while placing the job in the wrong row.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[box] (rank) at (0,0) {\code{Ranking}};
\node[box] (disp) at (2.35,.65) {\code{Dispatch}};
\node[box] (cap) at (4.95,.65) {\code{Capacity}};
\node[box] (margin) at (3.65,-.65) {\code{Margin}};
\node[box] (comb) at (7.3,0) {\code{Combine}};
\node[box] (rc) at (10.65,0) {\code{RobustCapacity}};
\node[box] (tr) at (10.65,-1.8) {\code{Trace} to \code{Workers}};
\node[box,fill=ocean!8] (test) at (6,-1.8) {\code{Budget} and \code{Bias}};
\node[box,fill=ocean!8] (cond) at (1.8,-1.8) {\code{Conditional}};
\draw[arr] (rank)--(disp);
\draw[arr] (disp)--(cap);
\draw[arr] (cap)--(comb);
\draw[arr] (rank)--(margin);
\draw[arr] (margin)--(comb);
\draw[arr] (comb)--(rc);
\draw[arr] (rc)--(tr);
\draw[arr] (rc.south west)--(test.north east);
\draw[arr] (test)--(cond);
\end{tikzpicture}
\caption{Imports, from dependency to client. The lower right box groups
the trace and worker modules. Shaded boxes belong to the supplement.
The two supplementary tests import the same library interface.}
\label{fig:moe}
\end{figure}

Figure~\ref{fig:moe} shows where the two representations meet.
\src{Combine}{combine_eq} turns an accepted grid into an equality of
integer outputs for a given value function. A capacity client can stop
one layer later. Listing~\ref{lst:route} formalizes
the opening example. The arguments of \code{robustCapacity} give $E$,
$k$, the coordinate radius and the nominal rows.
\begin{lstlisting}[float=htbp,caption={Reserving slots for a two-token batch (\texttt{RouteClient.lean})},label={lst:route}]
import Moe.RobustCapacity
open Moe

def scores : Matrix := [[2, 0], [0, 2]]

example : robustCapacity 2 1 0 scores = 1 := by decide
example : robustCapacity 2 1 1 scores = 2 := by decide

theorem reserve : $\forall$ ys, Nearby 2 1 scores ys $\to$
    $\exists$ grid, check 2 2 (route 2 1 ys) grid = true := by
  exact (robust_capacity_iff scores (by decide) 1 2).mp (by decide)
\end{lstlisting}
The two evaluations compute widths. The last proof turns a closed
inequality into a statement about \emph{every} pair of perturbed rows.
It never enumerates the possible grids. For actual worker output the
client can continue along the right branch of Figure~\ref{fig:moe}
and check a particular trace (Section~\ref{sec:workers}).

\section{The cost of crossing a cutoff}\label{sec:row}
Consider a single nominal row $s$. Allow each score to change by at most
$a\in\N$ in either direction. For $k>0$, let $j$ be the last nominal
selection. Define the entry radius of expert $e$ by
\begin{equation}\label{eq:radius}
 d_e(s)=\max\!\left(0,\left\lceil
 \frac{s_j-s_e+\ind{j<e}}{2}\right\rceil\right).
\end{equation}
An already selected expert has radius zero, including $e=j$. If $k=0$
no expert can enter and the required capacity is identically zero.
We henceforth take $k>0$ unless otherwise stated.

\begin{lemma}[Target stress]\label{lem:target}
Expert $e$ can occur in the top $k$ of some row at distance at most $a$
in the maximum norm if and only if $d_e(s)\le a$. The row obtained by
adding $a$ to $e$ and subtracting $a$ from every other score attains
this possibility.
\end{lemma}
\begin{proof}
Membership means fewer than $k$ other indices precede $e$. Every index
preceding $e$ in the proposed row precedes it in any allowed row, by
the endpoint inequalities and fixed tie rule. Thus the proposed row
minimizes the number of predecessors.

All competitors retain their mutual order. If $e$ is excluded nominally,
it must pass the old $k$th element $j$. After subtracting a common shift
this amounts to comparing $(s_e+2a,e)$ against $(s_j,j)$. At equality
of the scores the larger index loses. Over integers this is the single
inequality $2a\ge s_j-s_e+\ind{j<e}$. A nominally selected index remains
selected under this perturbation and also satisfies the inequality.
\end{proof}

For example, the gap of two in the opening example gives entry radius
two for the first row's excluded expert and one for the second row's.
A tie-blind test returning one on both rows overestimates the first
expert's vulnerability to replacement.

\subsection{Set stability versus load}
If $k<E$ and $\ell$ is the first excluded expert, the smallest error
radius at which the \emph{set} can change is $d_\ell(s)$. The first
excluded expert is the strongest excluded competitor. Equivalently,
depress every selected score and raise every excluded one. Internal
orders on the two sides are preserved and only the boundary needs to
be checked. The library's \src{Margin}{stable_iff} proves the decision
procedure and \src{Margin}{unstable_witness} supplies a violating row.
With $k=E$ the set is constant even though its order need not be.

For a box of independent score errors of radius $a$, the maximum load
of expert $e$ is exactly the number of rows with $d_e(s_t)\le a$.
Apply Lemma~\ref{lem:target} to all rows with the \emph{same target}.
In fact a single shared vector, equal to $+a$ on $e$ and $-a$ elsewhere,
already attains this bound. Although a shared vector allows fewer score
matrices than a full box, it gives the same maximum load at each expert.

\begin{remark}
A vector of componentwise peak loads need not be realizable as a batch.
With one tied token, $k=1$, two experts and radius one, the peaks are
$(1,1)$ but exactly one job exists. Taking the maximum of the peaks is
exact for a common row width. Summing them counts two different
realizations.
\end{remark}

\section{Shared biases and a batch budget}\label{sec:batch}
A bound on the worst possible error in every row can be too coarse if
large deviations are rare. Consider a common error and a separate
budget for row-specific deviations. For $g,B\in\N$ define
\begin{equation}\label{eq:uncert}
 \mathcal U_{g,B}(S)=
 \left\{Y:\ y_t=s_t+u+v_t,\quad
         \|u\|_\infty\le g,\quad
         \sum_t\|v_t\|_\infty\le B\right\},
\end{equation}
with integer vectors throughout. The bias $u$ can differ by expert and
must be the same across all tokens. The private vectors $v_t$ may
differ by token. At $B=0$ the preceding shared-vector observation applies.
At $g=0$, raising the radius on one row spends resources that can no
longer be used on the others.

For a target $e$ put
\[
 p_{te}(g)=(d_e(s_t)-g)_+ .
\]
Sort these prices in nondecreasing order $p_{(1)e}\le\cdots\le p_{(T)e}$,
keeping repeated values. Put $F_e(0)=0$ and $F_e(m)=\sum_{a=1}^m p_{(a)e}$
for $1\le m\le T$.

\begin{theorem}[Exact capacity]\label{thm:main}
For each $e$ and $0\le m\le T$, some $Y\in\mathcal U_{g,B}(S)$
satisfies $L_e(Y)\ge m$ if and only if $F_e(m)\le B$. Consequently
the least width satisfying~\eqref{eq:quant} is
\begin{equation}\label{eq:capacity}
 \capr(S;g,B)=\max_{0\le e<E}\ \max\{m\in[0,T]\cap\Z:F_e(m)\le B\}.
\end{equation}
Equivalently, width $C<T$ is sufficient exactly when
$\min_e F_e(C+1)>B$.
\end{theorem}
\begin{proof}
Suppose $m$ rows in an admissible batch select $e$. For each such row,
the triangle inequality and Lemma~\ref{lem:target} imply
$d_e(s_t)\le g+\|v_t\|_\infty$. The sum of the $m$ cheapest private
prices is at most the price of these rows, hence at most $B$.

Conversely, choose the $m$ cheapest rows, breaking any price ties
arbitrarily. Let $z^e$ have component $+1$ on $e$ and $-1$ elsewhere.
Take $u=g z^e$ and put $v_t=p_{te}(g)z^e$ on the chosen rows and
zero elsewhere. The common bias is legal and the total private charge
is $F_e(m)$. Each chosen row now favors the target with radius
$g+p_{te}(g)\ge d_e(s_t)$. Other rows might select $e$ as well, which
is consistent with the lower bound of $m$ selections.

If all the displayed maxima are at most $C$, every possible batch
packs by Proposition~\ref{prop:loss}. If some maximum exceeds $C$,
the constructed batch for that expert refutes feasibility. This proves
both the formula and the strict inequality test.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.78cm,y=.47cm,font=\small]
\foreach \i in {1,...,6} {
 \draw[slate!18] (0,\i)--(12,\i);
 \node[left] at (0,\i) {\i};}
\foreach \i in {0,2,4,6,8,10,12} {
 \draw[slate] (\i,0)--++(0,-.1) node[below] {\i};}
\draw[->,ink] (0,0)--(12.65,0) node[right] {$B$};
\draw[->,ink] (0,0)--(0,6.72) node[above] {$C^\star$};
\draw[thick,ink] (0,2)--(1,2)--(1,3)--(3,3)--(3,4)--(6,4)--(6,5)--(11,5)--(11,6)--(12,6);
\draw[thick,rust,dashed] (0,3)--(1,3)--(1,4)--(3,4)--(3,5)--(7,5)--(7,6)--(12,6);
\foreach \x/\y in {0/2,1/3,3/4,6/5,11/6} \fill[ink] (\x,\y) circle (2.2pt);
\foreach \x/\y in {0/3,1/4,3/5,7/6} \fill[rust] (\x,\y) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
\draw[ink,thick] (7.25,2.45)--++(1,0) node[right,ink] {$g=0$};
\draw[rust,dashed,thick] (7.25,1.25)--++(1,0) node[right,rust] {$g=1$};
\end{tikzpicture}
\caption{Minimum width for the six rows of Example~\ref{ex:step}.
Markers indicate the first integer budget achieving a new width.
One shared unit reduces the cost of admitting all six tokens from
eleven private units to seven.}
\label{fig:step}
\end{figure}

\begin{example}\label{ex:step}
Take $k=1$, $E=3$ and the following rows.
\[
 (6,0,0),\ (6,0,0),\ (0,2,0),\ (0,4,0),\ (0,0,6),\ (0,0,10).
\]
Every expert has two nominal jobs. The sorted entry radii are
$(0,0,1,2,3,5)$, $(0,0,3,4,4,5)$ and $(0,0,2,3,4,4)$.
Expert zero has the cheapest prefixes for $g=0,1$. Its respective
positive breakpoints are $(1,3,6,11)$ and $(1,3,7)$, as in
Figure~\ref{fig:step}. With $g=1$ and $B=3$, it suffices to spend
one private unit on the fourth row and two on the fifth. Together with
the common shift $(1,-1,-1)$ this sends five tokens to expert zero.
\end{example}

\subsection{Consequences and limitations}
For fixed $g$ the integer sequence $F_e$ is convex in the discrete
sense, since differences are the sorted prices. Sorting the radii once
also serves every $g$, as truncation preserves their order. Store prefixes
of the sorted radii and locate by binary search the last radius at most
$g$. Then $F_e(m)$ is a difference of prefixes minus $g$ times the
number of charged rows. This gives a convenient implementation for
repeated budget queries. With arrays and comparison sorting, preprocessing
takes $O(TE\log(E+1)+ET\log(T+1))$ time and $O(ET)$ space. The Lean checker
caches each score array and its cutoff. It sorts price lists anew for
each tested width. The preprocessing bound describes the prefix index,
independent of this simpler checker.

With $g=0$, every new membership costs at least one integer unit. Thus
$\capr(S;0,B)\le \capr(S;0,0)+B$. There is no corresponding additive
bound by $g$ alone, since one common shift can affect many rows. More
generally, the construction works because the same bias favors a given
expert on every row. If an error is a single scalar added to \emph{all}
scores, no ranking can change. Replacing that scalar by an independent
box may strictly overestimate capacity. Likewise a model of input
perturbations that restricts which score directions are attainable
requires its own reachability argument.

\section{Can one bias explain the selections?}\label{sec:inverse}
A dispatcher may record the selected IDs as well as a vector of scores.
A load below the calculated capacity tells us little about whether a
particular set of choices could have come from those scores. We ask the
inverse question at $B=0$. Given one $k$-element set $A_t$ per row, is
there a single vector $u$ such that $\Top_k(s_t+u)$ has underlying set
$A_t$ for every $t$? If so, how small can $\|u\|_\infty$ be?

Make a graph on the experts. For each $i\in A_t$ and $j\notin A_t$,
add the edge $j\to i$ of weight
\[
 w_t(j,i)=s_{tj}-s_{ti}+\ind{j<i}.
\]
A solution must put each selected expert ahead of each excluded one.
These comparisons are sufficient too, since the set already has size
$k$. Thus we have a system of integer difference constraints
$u_i-u_j\ge w_t(j,i)$. We use the usual path construction for these
constraints~\cite[\S22.4]{clrs}, reversing signs to work with lower
bounds. The minimum span of a feasible potential also follows from
shortest paths~\cite[slide 43]{span}. Centering this span over the
integers gives the radius relevant to the router.

\begin{proposition}[Least compatible bias]\label{prop:inverse}
A bias exists exactly when there is no directed cycle of strictly
positive weight. In that case, let $W$ be the maximum weight of any
walk, including walks of length zero. For $E>0$ the least possible
integer radius is $g_\ast=\lceil W/2\rceil$.
\end{proposition}
\begin{proof}
Summing the constraints along a walk bounds its weight by the bias at
its end minus that at its start. A cycle therefore has weight at most
zero. Any walk of weight $W$ forces $2\|u\|_\infty\ge W$.

Conversely, if all cycles are nonpositive we can erase repeated-vertex
segments without decreasing the weight. There are only finitely many
simple paths. Write $v_i$ for the greatest weight of a walk ending at
$i$. Extending a maximizing walk to $j$ by the edge $j\to i$ gives
$v_i\ge v_j+w_t(j,i)$. Since $0\le v_i\le W$, taking
$u_i=v_i-\lceil W/2\rceil$ attains the lower bound while preserving every
difference.
\end{proof}

\subsection{Small certificates}
An impossibility certificate gives a positive closed walk. For a claimed
minimum $g$ a certificate gives a bias within the bound and a walk of
weight at least $2g-1$. Both are needed. The bias gives an upper bound
by reranking all the rows. The walk rules out every smaller integer
radius, even if its endpoints have no special role in the reranking.

Our producer starts all labels at zero and relaxes the constraints,
retaining a path witnessing each label. It can scan a row in linear time
apart from recording paths. Choose the highest scoring excluded expert
$j$ under the current labels, breaking ties by least ID. This $j$
maximizes $v_j+w_t(j,i)$ for \emph{every} selected $i$. At a tie it gets
the extra unit whenever any tied competitor would, and an expert a full
point behind cannot improve the bound. Relaxing selected labels leaves
the excluded labels unchanged within this row. A strict improvement
that repeats a vertex on its witnessing path supplies a positive cycle.
Otherwise after $E-1$ complete scans all simple paths have been accounted
for, and a further scan suffices to detect convergence or a cycle.

\code{anc/Bias.lean} verifies the certificates independently of this
search. It reads a walk backwards, checking a token and an excluded ID
at each step. The library's \code{frontier} lemma and \code{edge_iff}
give the inequality for each step. The induction \code{walk_bound}
telescopes them. For the upper bound, \code{fast_eq} justifies merge sort
and a permutation test ignores the order within the chosen IDs.
\code{Moe.Inverse.sound} proves that acceptance gives either a least
radius or impossibility even without a bound. Completeness of the path
construction is the mathematical argument above. The proof of checker
soundness does not require the search to find an answer.

\section{Sizing the next batch}\label{sec:condition}
Suppose we know a bound $g$ and have already observed some top-$k$
sets. A new batch arrives with nominal scores but no selections. Can
we use the old observations to size the new dispatch? Computing loads
for one fitted vector would discard the remaining uncertainty. Keeping
only the bound would discard the comparisons we have learned.

Let $\mathcal P$ consist of all integer biases of norm at most $g$
consistent with the old sets. Assume $\mathcal P\ne\varnothing$.
Adjoin a vertex $z$ with value zero to the comparison graph, and
edges $z\to i$ and $i\to z$ of weight $-g$ for every expert. Write
$D(i,j)$ for the greatest weight of a walk from $i$ to $j$ in this
augmented graph. All pairs are connected and no cycle is positive,
so the maxima exist and $D(i,i)=0$. This is the usual closure of
a difference-bound matrix with the signs reversed~\cite{dbm,dbmcheck}.

\begin{theorem}[Simultaneous admission]\label{thm:conditional}
For each expert $e$ put
\[
             u^e_i=D(e,i)-D(e,z).
\]
Then $u^e\in\mathcal P$. On any new row $s$,
\[
 e\in\Top_k(s+u^e)
   \quad\Longleftrightarrow\quad
 \exists u\in\mathcal P,\ e\in\Top_k(s+u).
\]
Consequently at zero private budget the least safe width is
$\max_e L_e(S+u^e)$, with the vector added to each row of the new batch.
\end{theorem}
\begin{proof}
For each edge, extending a best walk from $e$ to its tail proves
the required difference inequality. Subtracting $D(e,z)$ sets the value
at $z$ to zero. The two edges incident to $z$ at each expert enforce
the box. For any other feasible $u$, summing along walks from $e$ gives
\[
                   u^e_j-u^e_e=D(e,j)\le u_j-u_e .
\]
Every competitor ahead of $e$ under $u^e$ must therefore be ahead of
$e$ under $u$, including at ties. The same $u^e$ works for every row.
Apply Proposition~\ref{prop:loss}, using a separate witness for each
expert whose peak load is being tested.
\end{proof}

\begin{example}\label{ex:tree}
Let $k=1$, $g=2$. The old rows $(0,0,-10)$ and $(-10,1,0)$
selected experts 1 and 2 respectively. Thus $u_1-u_0\ge1$ and
$u_2-u_1\ge2$ (Figure~\ref{fig:path}). For the new rows $(2,0,0)$
and $(5,0,0)$, the first must select expert 2, and the second must
select expert 0 by the box bound. Width one suffices. With the box
alone, the zero bias sends both rows to expert 0.
\end{example}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=3cm,y=1cm,font=\small]
\foreach \i/\l/\s in {0/0/{-1},1/1/0,2/2/2,3/z/0}{
  \node[draw=ink,fill=ink!4,circle,minimum size=7mm] (v\i) at (\i,0) {$\l$};
  \node[below=1.5mm of v\i] {$\s$};}
\draw[arr] (v0) -- node[above] {$+1$} (v1);
\draw[arr] (v1) -- node[above] {$+2$} (v2);
\draw[arr,rust] (v2) -- node[above] {$-2$} (v3);
\node[anchor=east] at (-.26,0) {vertex};
\node[anchor=east] at (-.26,-.72) {value};
\end{tikzpicture}
\caption{A tree of tight edges rooted at expert 0 for Example~\ref{ex:tree}.
The first two edges use observed choices. The last uses the bound
on expert 2. The values below the nodes fix the value of $z$ to zero.}
\label{fig:path}
\end{figure}

\begin{corollary}[Private errors after calibration]\label{cor:conditioned}
Allow a private budget $B$ on the new rows only. Replace the prices
in Theorem~\ref{thm:main} by
\[
                  p^{\mathcal P}_{te}=d_e(s_t+u^e).
\]
With this change the same sorted-prefix formula gives the least
width for every $u\in\mathcal P$ and every legal private error.
In particular, for $E,k>0$ the minimum budget requiring width $T$ is
\begin{equation}\label{eq:full}
                  B_{\rm full}=\min_e\sum_t p^{\mathcal P}_{te}.
\end{equation}
\end{corollary}
\begin{proof}
Fix a target $e$ and suppose some feasible $u$ and private vectors
$v_t$ attain $m$ hits on $e$. Apply Theorem~\ref{thm:conditional}
to the rows $s_t+v_t$. Replacing $u$ by $u^e$ keeps every hit at the
same private cost. Conversely $u^e$ is feasible. Thus the entire
question for $e$ reduces to the nominal matrix with $u^e$ added,
no remaining shared uncertainty, and the same private budget.
Apply Theorem~\ref{thm:main} with $g=0$. Taking the cheapest full
prefix proves~\eqref{eq:full}.
\end{proof}

With distinct target vectors, a nominal sort can no longer be reused
across targets. There is a cheaper way to \emph{check} the proposed
prices. For a nonzero price $p$, count the experts ahead of $e$ on
the row $s_t+u^e+p z^e$ and again at $p-1$. The counts must lie on
opposite sides of $k$. At zero only the first test is needed.
Monotonicity certifies minimality. These tests take $O(TE^2)$ integer
comparisons across the new rows, once per table, regardless of the
number of private budgets later queried.

\subsection{Certifying conditional width}
The producer computes the closure in $O(E^3)$ time after building
the graph. It supplies one vector per target and a directed tree of
tight edges rooted at that target. Such a tree exists because every
maximum-weight walk uses only tight edges for the potential $D(e,-)$.
In \code{Bias.lean}, \code{upper} checks the proposed bias and the old
sets by sorting. A tree edge must start at a reached vertex. A comparison
edge points to an old row that justifies its weight. A box edge uses
one of the two bounds. The induction \code{spans_bound} then proves
the relative inequalities in the proof above. Counting earlier experts
gives the exact load on the new rows, and \code{conditional_iff}
connects the maximum of these loads to the dispatch checker at $B=0$.
No all-pairs algorithm enters the proof.

\code{Conditional.lean} proves Corollary~\ref{cor:conditioned} for
accepted trees and price lists. The key lemma \code{reaches_mono}
allows both a more favorable bias and a larger private radius in
one comparison. The lemma \code{move} takes a sublist of affordable
prices to the same positions in a cheaper list, even if prices coincide.
In the reverse direction the charged prices are attainable using
the accepted bias itself. The theorem \code{budget_iff} quantifies
over both the budget and the proposed width, after checking the
certificate once. Its conclusion, as in \code{fastPass_iff} below,
concerns an accepted grid for each possible batch.

\section{Connecting the formula to Lean}\label{sec:lean}
\subsection{The box and the budget tests}
The library theorem \src{RobustCapacity}{robust_capacity_iff} has the
following type, with \code{n} denoting $E$.
\begin{lstlisting}
robustCapacity n k $\varepsilon$ xs $\le$ cap $\leftrightarrow$
  $\forall$ ys, Nearby n $\varepsilon$ xs ys $\rightarrow$ $\exists$ g, check n cap (route n k ys) g = true
\end{lstlisting}
It uses a rank count (\src{RobustCapacity}{mem_iff_rank}) and proves
\src{RobustCapacity}{favor_max} for a target in one row. A list
induction lifts the bound to the batch. The theorem
\src{RobustCapacity}{peak_load_attained} realizes the bound by applying
one target-favoring map to all rows.

The ancillary file keeps the dispatch checker and changes the uncertainty
relation. In \code{Moe.Budget.allowed} a score function $u$ is existentially
quantified \emph{outside} the recursion over rows. Each row pays some
$r\le b$ of the remaining budget $b$ and lies within radius $r$ of
the biased row. Taking $r=\|v_t\|_\infty$ proves that this recursion
represents~\eqref{eq:uncert}. In the other direction the witnesses $r$
bound the sum of the private norms. Every realized row must have length
$E$. The input driver also checks nominal widths, avoiding dependence
on the default value used by total list lookup.

\begin{lstlisting}
theorem fastPass_iff (xs : Matrix) (hk : k $\le$ n) (g B C : Nat) :
    fastPass n (xs.map (tableRow n k)) g B C = true $\leftrightarrow$
      $\forall$ ys, allowed n g B xs ys $\rightarrow$
        $\exists$ grid, check n C (route n k ys) grid = true
\end{lstlisting}

\subsection{Proof structure}
The code first defines a specification price by searching the radii
$0,\ldots,B$ for the first successful call to \code{canReach}. A price
of $B+1$ records failure. The specification works even when $k=0$.
The proof then separates the following steps.

\begin{enumerate}
\item \code{charge} extracts a sublist of the original price list from
any admissible batch. Its length is the target load and its sum fits
the budget. Conversely \code{realize} recurses on a sublist proof and
constructs the stressed rows under a common extremal bias. These lemmas
yield \code{attainable}, the two directions of the load test.
\item \code{move} transports a chosen sublist through a permutation,
preserving sum and length. \code{prefix_le} proves that on a sorted list
a prefix is no dearer than any sublist of at least that length.
\code{affordable} combines them with merge sort. Treating choices as
sublists preserves multiplicity when different tokens have equal prices.
\item \code{cutoff} proves the nominal boundary test. If a favorable
comparison still excluded the target, every member of the new top $k$
would have to be in the old top $k$ with its last element removed. The
reverse failure gives the symmetric cardinality contradiction.
\code{price_eq} uses integer arithmetic to replace the search by
$\min(B+1,p_{te}(g))$ and \code{tableRow_eq} handles a missing cutoff.
\end{enumerate}

Finally, \code{passes_iff} and \code{fastPass_iff} relate the search and
cutoff procedures to actual grids. Their axiom reports contain
\code{propext}, \code{Classical.choice} and \code{Quot.sound}. The driver
checks both $C$ and, when positive, failure at $C-1$. Monotonicity of
Proposition~\ref{prop:loss} then gives minimality. An execution on JSON
requires correct decoding and execution of the checker. The universal
Lean theorem is about the decoded score lists.

\subsection{A client that proves minimality}\label{sec:budgetclient}
For the supplementary test, duplicate the two rows from
Section~\ref{sec:routeclient}. Each expert now starts with two jobs.
A private budget of one can move a single token to expert zero. A
shared bias of radius one can move both copies simultaneously. These
are three queries on one table of cutoffs. In Listing~\ref{lst:budget},
the arguments following \code{cuts} are $g,B,C$, in that order.
\begin{lstlisting}[basicstyle=\footnotesize\ttfamily,float=htbp,caption={Certifying the least positive width (\texttt{BudgetClient.lean})},label={lst:budget}]
import Budget
import RouteClient
open Moe Moe.Budget

def cuts := (scores ++ scores).map (tableRow 2 1)
#guard fastPass 2 cuts 0 1 2 == false
#guard fastPass 2 cuts 0 1 3 == true
#guard fastPass 2 cuts 1 0 3 == false

def enough (n k g b c : Nat) (xs : Matrix) : Prop :=
  $\forall$ ys, allowed n g b xs ys $\to$
    $\exists$ grid, check n c (route n k ys) grid = true

theorem least {n k g b c : Nat} (xs : Matrix) (hk : k $\le$ n)
    (yes : fastPass n (xs.map (tableRow n k)) g b (c+1) = true)
    (no  : fastPass n (xs.map (tableRow n k)) g b c = false) :
    enough n k g b (c+1) xs $\land$
      $\forall$ d, enough n k g b d xs $\to$ c+1 $\le$ d := by
  refine $\langle$(fastPass_iff xs hk g b _).mp yes, ?_$\rangle$
  intro d hd
  apply Nat.le_of_not_gt
  intro h
  have smaller : d $\le$ c := by omega
  have ok := (fastPass_iff xs hk g b c).mpr fun ys hy =>
    (feasible n k c ys).mpr
      (Nat.le_trans ((feasible n k d ys).mp (hd ys hy)) smaller)
  simp [no] at ok
\end{lstlisting}
The three \texttt{\#guard} commands are executable regression checks.
The separate theorem \code{least} accepts proofs of two Boolean
equalities on arbitrary inputs. If a smaller width $d$ worked, the
public lemma \code{feasible} would move each of its witnesses to width
$c$, contradicting the negative test. This is the only monotonicity
argument the client needs. The same argument applies to a new uncertainty
model once it supplies an equivalence with the same grid predicate.

\section{Checking a realized dispatch}\label{sec:workers}
The capacity theorem supplies slots for every allowed score matrix.
Checking what happened in those slots requires more evidence.

\subsection{Job identity}
For a fixed integer contribution function $f(t,e)$,
\src{Combine}{combine_eq} shows that grouping the decoded contributions
by source token gives $\sum_{e\in\Top_k(y_t)} f(t,e)$. The proof
restricts the grid permutation to one token before summing. In particular,
\src{Combine}{stable_sum} needs contributions to stay fixed when scores
change. A score-dependent gate can change the sum even when the selected
set is stable. Slot-dependent values require the rank as well as the
expert identity.

A distributed trace can include physical reads. Each job has an index
in the logical job list. Worker evidence includes the incoming packet,
the local expert and slot, the features gathered at that slot, the
intermediate activation and scalar response, and the tagged return.
The checker admits local reordering, verifies the destination reconstructed
from the physical placement, and requires the inverse lookup to restore
the appropriate job. The statements
\src{Workers}{worker_exact}, \src{Workers}{wire_perm} and
\src{Workers}{combined_exact} in \code{Moe.Workers.Trace} connect the
recorded computations to the independent single-process sum.
Figure~\ref{fig:worker} shows an observation lost by a weaker check.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small]
\node[box] (job) at (0,0) {Job 5\\token 2, expert 2};
\node[box] (read) at (4,.77) {Received input\\$(-2,3,1)$};
\node[box,draw=rust,fill=rust!5] (err) at (4,-.77) {Changed input\\$(-1,3,1)$};
\node[box] (relu) at (7.25,0) {ReLU\\$(0,6)$};
\node[box] (back) at (9.87,0) {Reply\\$(5,-11)$};
\draw[arr] (job.east)--(read.west);
\draw[arr,rust,dashed] (job.east)--(err.west);
\draw[arr] (read.east)--(relu.west);
\draw[arr,rust,dashed] (err.east)--(relu.west);
\draw[arr] (relu)--(back);
\end{tikzpicture}
\caption{A masked worker error. Only the upper read agrees with the
received job. Both paths have the same tagged response and final
weighted output.}
\label{fig:worker}
\end{figure}

\subsection{A diagnostic example}
In the two-rank example \code{workers.json}, expert 2 runs on rank 1.
Its input for job 5 comes from receive offset 1. The hidden activation
and response are
\[
 h=\operatorname{ReLU}\left(
 \begin{pmatrix}1&-3&1\\0&2&1\end{pmatrix}x+
 \begin{pmatrix}0\\-1\end{pmatrix}\right),\qquad
 y=4h_1-2h_2+1 .
\]
Changing just the first input component from $-2$ to $-1$ leaves the
first preactivation negative and the second unchanged. The other selected
expert returns $32$, so token 2 still receives $32+3(-11)=-1$. Every
communication payload and all four final totals agree. The input check
rejects the faulty run at \code{worker_input}. In a separate control,
changing the scalar to $-10$ before scatter changes the total to $2$ and
triggers \code{worker_output}. This distinction can localize a faulty
gather even when comparing final outputs would approve the run.

\section{Evaluation}\label{sec:experiments}
Enumeration checks exactness against the definition. An ONNX experiment
checks an integer-valued router against a runtime, then tests a specific
padding policy. A larger replay uses public score vectors to measure the
formula away from small examples. The results are counts on fixed inputs,
with no distributional assumption about production batches.

\subsection{Exhaustive small cases}
In the library suite, entries from $\{-1,0,1\}$, one to four experts,
all positive $k\le E$ and radii zero to two give $242\,118$ perturbed
rows. A second test enumerates $81$ nominal two-token, two-expert
matrices and all $81$ coordinate perturbations of radius one on each.
The $6\,561$ complete batches check the box maxima. Tests also exercise
200 weighted plans and reordered traces, invalid inputs, and the failure
of a modified exported selection proof.

The new calculation enumerates two-token matrices over the same alphabet.
For $E=2$ it uses $B=0,1,2$ and for $E=3$ it uses $B=0,1$. Both use
$g=0,1$ and every $0<k<E$. It enumerates every legal vector $u$ and
both private vectors in~\eqref{eq:uncert}, sorts the resulting rows,
and records the maximum load at each target. There are $1\,208\,358$
decompositions before looping over $k$, counting distinct decompositions
even when they give the same realized scores. All $18\,468$ comparisons
of individual target maxima agreed with the price formula.

\subsection{A one-slot padding policy}
Using seed 7023 we regenerated the library's 40 CPU ONNX cases for
$(E,k)=(4,2),(5,1),(8,4),(8,8),(32,4)$ and token counts
$1,2,3,4,8,16,32,64$. The six-dimensional hidden vectors and router
weights have small integer entries. Their products and partial sums are
exactly representable in binary32. The first token is zero to exercise
ties. For all 650 tokens and 2,470 jobs, the two optimization configurations
of ONNX Runtime agreed with the integer reference and the Lean routing
check. The generated dispatch reverses local job order and leaves a hole
at the first slot. Its width is the nominal peak plus one.

\begin{table}[tb]
\centering\small
\caption{Forty controlled batches. The sum is over their minimum widths.
The last two columns count increases over nominal and cases where even
nominal plus one cannot serve all allowed scores.}
\label{tab:ort}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Shared $g$ & Private $B$ & Sum of widths & Larger & Too narrow\\
\midrule
0&0&391&0&0\\
0&1&410&19&0\\
0&4&443&24&13\\
1&0&441&21&10\\
1&4&477&24&16\\
2&0&487&24&13\\
\bottomrule
\end{tabular}
\end{table}

We checked six scenarios on each batch with both the price calculation
and the Lean driver (Table~\ref{tab:ort}). When $g=0,B=1$, one spare
slot always suffices by the integer argument of Section~\ref{sec:batch}.
A uniform box of radius one would require a sum of widths of 441 in
place of 410. Under a shared bias alone with $g=1$, that total of 441
is necessary, and the nominal-plus-one policy is insufficient on a
quarter of the batches. This is a statement about possible scores,
independent of whether a runtime actually produced those errors.

\subsection{Public probes}
The \texttt{router\_probes} subset of~\cite{probes} provides all 256
logits for each of 4,224 observations. We treated each file and layer
as one group, obtaining $12\cdot11=132$ batches of 32 rows. These are
analytical groupings of sparse observations. We used every split and
kept the observations in file order. The experiment ranks the supplied raw logits in
descending order with the index tie rule, sets $k=8$, and rounds each
score after multiplication by 256 to the nearest integer with ties to even.

Only 43 of the 4,224 \emph{unrounded} top-eight sets equal the separately
recorded native sets. The fields alone do not determine the additional
processing used by the native router. Rounding changes 125 sets relative
to the raw-logit ranking and produces 221 rows tied across the cutoff.
We therefore report capacities for the specified integer router on these
vectors. Inferring native routing behavior from them would be unwarranted.

\begin{table}[tb]
\centering\small
\caption{Sum of exact widths across 132 public-probe groups, each of size
32. Parentheses give groups strictly above their nominal width.}
\label{tab:probes}
\begin{tabular}{@{}rccccc@{}}
\toprule
&\multicolumn{5}{c}{Private budget $B$}\\
\cmidrule(lr){2-6}
$g$&0&1&4&16&32\\
\midrule
0 &3,515 (0)&3,527 (12)&3,563 (41)&3,657 (81)&3,732 (92)\\
1 &3,528 (12)&3,538 (18)&3,578 (47)&3,671 (82)&3,745 (93)\\
4 &3,577 (41)&3,594 (47)&3,629 (64)&3,713 (85)&3,776 (94)\\
16&3,752 (83)&3,757 (83)&3,777 (86)&3,851 (92)&3,899 (95)\\
\bottomrule
\end{tabular}
\end{table}

The median nominal width is 29 out of 32. At $g=16,B=32$ the median
reaches 32 (Table~\ref{tab:probes}). With either a shared bias of four
or a private budget of four, 41 groups require larger widths, but the
sums differ by 14. Equal counts of affected groups can conceal different
required widths. For every group and scenario we explicitly perturbed the
rows in favor of a maximizing expert, sorted the resulting scores again,
and recovered the claimed load. The Lean driver additionally checks the
proposed width and its predecessor against the proved test. Increasing
the first nominal width by one caused the driver to reject the workload,
as the smaller width already sufficed.

\subsection{Fitting the recorded selections}
We next held the recorded sets fixed and varied the scores supplied to
Proposition~\ref{prop:inverse}. We used both $x$ and the sigmoid
$\sigma(x)=1/(1+\exp(-x))$, motivated by the gating experiments of
Wang et al.~\cite[\S4.1]{bias}. A strictly increasing transformation
preserves the order before rounding, but changes the gaps to which a
bias is added. For each map we multiplied by $D$ and rounded to nearest
with ties to even. The reader promotes each binary32 input exactly and
evaluates the sigmoid at 40 decimal digits of working precision. The
proof starts at the resulting integer arrays.

We first allowed a separate bias in each of the 132 groups. We then
pooled files at the same layer, requiring one bias for all observations
of that layer. The 75 pooled groups contained 32, 64 or 96 rows
(26, 41 and 8 groups, respectively). Table~\ref{tab:fit} counts
solutions. The compiled Lean checker accepted 554 minimum-radius
certificates and 274 positive cycles. It rejected both an empty cycle
and a spurious lower bound for a positive radius.

\begin{table}[tb]
\centering\small
\caption{Compatibility with one shared bias per group. Medians of
$g_\ast$ use only feasible groups, in integer units at scale $D$.
The last column counts feasible pooled groups for which the robust
width at $(g_\ast,0)$ equals the entire group size.}
\label{tab:fit}
\begin{tabular}{@{}lr rr rrr@{}}
\toprule
 & &\multicolumn{2}{c}{File and layer}&\multicolumn{3}{c}{Pooled by layer}\\
\cmidrule(lr){3-4}\cmidrule(l){5-7}
Score& $D$ & Fits / 132 & Median & Fits / 75 & Median & Full width\\
\midrule
$x$&256 &66&177.5&28&191.5&27\\
$x$&65,536&68&45,325.5&28&48,928&27\\
$\sigma(x)$&256 &105&35&52&40.5&48\\
$\sigma(x)$&65,536 &132&8,726.5&75&9,154&70\\
\bottomrule
\end{tabular}
\end{table}

For one short obstruction take layer 4 of the first file listed in
\code{probes.json} and the raw score map with $D=256$. In zero-based
row 7, expert 211 with score $-358$ is selected ahead of expert 207
with score $-209$. In row 22, expert 207 with score $-58$ is selected
ahead of 211 with score $-189$. The two requirements are
\[
 u_{211}-u_{207}\ge150,\qquad u_{207}-u_{211}\ge-131.
\]
Their sum gives $0\ge19$. The nominal width is 29 and the recorded
width is only 8. In fact, for all four maps and both groupings, the
nominal width always accommodated the observed load, including every
case of incompatible selections.

At the finer sigmoid scale all pooled selections admit a shared bias.
This is a fit on the same observations used to construct the constraints.
Many biases can explain a set of choices. The fit does not identify the
original computation or predict an unseen selection. Using the price
formula in Python at the \emph{minimum} compatible radius still requires
full width for 70 of the 75 layers. A small set of observations can
therefore constrain a bias quite differently from the box defined only
by its norm.

\subsection{Using the earlier selections}
We used the 49 layers with observations in more than one file. In the
order of \code{probes.json}, we held out the last file for each layer.
The other files provided the old comparisons. We used the finer sigmoid
map and fixed $g=32{,}768$, half the unit interval in these coordinates.
The preceding full-data fits establish compatibility at this radius.
The experiment measures what is implied by part of the record once the
map and radius are specified. The choice of map used the full data, so
this split cannot validate the map on independent data.

\begin{table}[tb]
\centering\small
\caption{Sum of widths on 49 groups of 32 new rows each. The second
to last column counts strict improvements over the box. The final
column sums the conditional per-expert peak loads, counting every
possible token--expert membership once.}
\label{tab:future}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Old rows & Layers & Recorded & Box & Conditional & Improved & Memberships \\
\midrule
32 &41&457&1,312&1,118&33&108,801\\
64 &8&87&256&176&8&9,960\\
\midrule
All&49&544&1,568&1,294&41&118,761\\
\bottomrule
\end{tabular}
\end{table}

The box alone allows any individual expert to win every row,
since the score range is less than $2g$ on these inputs. The prior
selections remove 282,647 of the 401,408 possible individual
memberships. They reduce the sum of widths by 274, or 17.5 percent
(Table~\ref{tab:future}). For layer 58 the bound falls from 32 to
15 and the observed peak is 12. The compiled checker verified all
$49\cdot256=12{,}544$ conditional loads, rejected a missing tree
and rejected an altered load. It requires empty selection lists on
the new rows. The recorded widths enter only the comparison after
the calculation.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.436cm,y=.055cm,font=\footnotesize]
  \foreach \y in {0,8,20,30,40,49}{
    \draw[slate!20] (0,\y)--(16,\y);
    \node[left] at (0,\y) {\y};}
  \draw[slate] (0,49)--(0,0)--(16,0);
  \foreach \x/\a in {0/0,4.0875/16,8.0056/256,12.0004/{4{,}096},16/{65{,}536}}{
    \draw[slate] (\x,0)--++(0,-1.5) node[below] {$\a$};}
  \node[above] at (8,50) {Groups requiring all 32 slots};
  \node at (8,-14) {Private budget $B$};
  \draw[very thick,ocean] (0,8)
      -| (5.6724,9) -| (5.9542,10) -| (6.0224,11) -| (6.1699,12)
      -| (6.4263,13) -| (6.7549,14) -| (7.1898,15) -| (8.1548,16)
      -| (8.6330,17) -| (8.9858,18) -| (9.3576,19) -| (9.3794,20)
      -| (9.7056,21) -| (9.8796,22) -| (10.8162,23) -| (10.9440,24)
      -| (11.4599,25) -| (11.7125,26) -| (12.3236,27) -| (12.4808,28)
      -| (12.5174,29) -| (12.6202,30) -| (12.6544,31) -| (12.7844,32)
      -| (12.7930,33) -| (12.7973,34) -| (12.9020,35) -| (12.9972,36)
      -| (13.0053,37) -| (13.1424,38) -| (13.2427,39) -| (13.4198,40)
      -| (13.5509,41) -| (13.7478,42) -| (14.0131,43) -| (14.0326,44)
      -| (14.0735,45) -| (14.5762,46) -| (14.8126,47) -| (14.8581,48)
      -| (14.8706,49) -- (16,49);
  \draw[rust,dashed] (11.46,0)--(11.46,25) --(2,25);
  \fill[rust] (11.46,25) circle(1.8pt);
  \node[above,rust] at (5.9,25) {median $2{,}816$};
\end{tikzpicture}\hspace{.25cm}%
\begin{minipage}[b]{.356\textwidth}
\centering\small
\begin{tabular}{@{}rrr@{}}
\toprule
$B$ & Width sum & Full\\
\midrule
0&1,294&8\\
256&1,349&15\\
1,024&1,404&22\\
4,096&1,481&26\\
16,384&1,555&42\\
65,536&1,568&49\\
\bottomrule
\end{tabular}
\vspace{.23cm}
\end{minipage}
\caption{Sensitivity to private errors on the 49 groups in
Table~\ref{tab:future}. The curve counts groups with
$B_{\rm full}\le B$, using a logarithmic scale for $1+B$.
The table also sums the least widths, giving each group its own
budget $B$.}\label{fig:conditional}
\end{figure}

The prices also measure how quickly private errors undo this reduction.
The median value of $B_{\rm full}$ was $2{,}816$ and the maximum was
$29{,}956$ (Figure~\ref{fig:conditional}). These are sums over a group,
in units of $1/65{,}536$ on the sigmoid scale. Eight groups already
required width 32 at zero budget. At $B=4{,}096$ this number rose to 26.
For layer 58 the width at that budget was 21, with all 32 slots
required only from $B=24{,}427$ onward. The checker verified 401,408
prices, all 294 budget queries and both sides of each positive
threshold in~\eqref{eq:full}. Altering a price, a width or a full-width
threshold in the first group led to rejection.

\subsection{Worker and runtime replay}
We regenerated the ONNX fixtures with ONNX Runtime 1.24.4, ONNX 1.20.1
and NumPy 2.4.3. The distributed tests used PyTorch 2.10.0 on CPU and
the Gloo backend. They checked 15 two-rank traces and generated 15
worker captures across two, three and four ranks, including five fault
cases. The regenerated files selected by the suite matched the archived
examples byte for byte. The library's theorem audit covered 461 declarations,
including generated proofs. The runtime tests do not verify the implementation
of a collective, network transport, floating-point softmax or memory safety.

\section{Related work}
\paragraph{Expert routing and capacity.}
Shazeer et al.~\cite{shazeer} introduced sparsely gated expert layers.
GShard~\cite{gshard} and Switch Transformers~\cite{switch} illustrate the
role of expert capacity in conditional computation. MegaBlocks~\cite{mega}
uses block-sparse computation to avoid discarding tokens under imbalanced
assignments. We fix equal-width rows. Expert biases appear in the
load-balancing rule of Wang et al.~\cite{bias}. We constrain them by a
box and observed comparisons, leaving the update rule unspecified.

Zhang, Chen and Tan~\cite{replicas} study correlated expert routing with
replicas and optional backups. Their Lean proofs treat which replicas
can serve a demand. Here each realized job has a fixed destination.
The uncertainty lies in which jobs are selected. We obtain finite-batch
extrema and scores attaining them.

Two other objectives illustrate why the batch matters. Tyagi~\cite{tyagi}
finds the infimum of the Switch loss over finite batches with strict
top-$k$ selections. StaVER~\cite{staver} samples experts and studies
continuity of expected selection frequencies. Our batch is fixed. Even a
selection attained only at a tie contributes to the required buffer size.

\paragraph{Uncertain rankings and robustness.}
Possible and certain membership in a ranking are established questions
in uncertain databases~\cite{feng}. The simple rank test used here
benefits from fixed multiplicity, integer scores and coordinate endpoints.
Budgeted uncertainty has a substantial history in robust optimization,
including Bertsimas and Sim~\cite{bs}. The sorted-prefix argument is
the unit-reward case of selection under a budget. The routing-specific part
is the exact price and the existence of a \emph{single} bias realizing
the chosen rows simultaneously. For the inverse problem, the
path criterion itself is classical. The CLRS-Lean development
formalizes a general feasibility result for difference constraints
over the reals~\cite{clrslean}, and Rizkallah~\cite{afp} verifies
shortest-path characterizations in Isabelle. Our checker connects
integral path bounds with the tie rule of the router and the minimum
bias radius. Online inverse optimization~\cite{inverse} seeks to learn
an objective from observed decisions. We test exact feasibility on a
fixed sample, then optimize the load over all consistent choices.

Pham et al.~\cite{metamoe} combine robustness of a top-one router
with that of a selected classifier. Stable routing is essential in their
heterogeneous case, where a change can leave the correct label space.
Park et al.~\cite{park} study preserving router decisions in quantization.
CertMoE~\cite{certmoe} certifies routing containment in a larger expert
pool and prediction consistency via probabilistic smoothing. We certify
storage for all allowed logit perturbations. A route change can preserve
the required width while altering the prediction.

\section{Reproduction and conclusion}
In \href{\githome/lean-moe-routing/tree/1dfb99c121947d89104201c2a5a2b1c347bb621e}{\texttt{lean-moe-routing}
at \texttt{1dfb99c12}} (Lean 4.35.0) set \code{A} to the
absolute ancillary path. From the paper directory,
\code{python3 -S anc/clients.py ROOT} checks the two complete clients
against the checkout in \code{ROOT/lean-moe-routing}. For the experiments,
use the optional dependencies for the first
two commands, then PyArrow 27.0.0 and NumPy 2.1.3.
\begin{lstlisting}[basicstyle=\footnotesize\ttfamily]
scripts/check.sh --ort --gloo
python "$\$$A/onnx_samples.py" > onnx_results.json
python "$\$$A/capacity.py" probes workload.json > capacity.json
python "$\$$A/native.py" workload.json
python "$\$$A/inverse.py" probes > inverse.json
python "$\$$A/condition.py" probes > condition.json
\end{lstlisting}
The reader fetches files pinned by \code{probes.json}. Compare all four
reports with the supplied files. For the proofs alone, after \code{lake build}, run
\begin{lstlisting}[basicstyle=\footnotesize\ttfamily]
T=$\$$(mktemp -d)
export LEAN_PATH="$\$$T:$\$$(lake env printenv LEAN_PATH)"
for m in Budget Bias Conditional; do
  lean --trust=0 --root="$\$$A" -o "$\$$T/$\$$m.olean" "$\$$A/$\$$m.lean"
done
leanchecker Budget Bias Conditional
\end{lstlisting}

The minimum width can be decided even when selections change. Each
target has one favorable direction across all rows. It remains to
characterize when this persists for shared uncertain input features.

\section*{Acknowledgment}
A generative AI tool (AI) drafted the manuscript and assisted with
the literature review, supplementary Lean proofs, experiments and
typesetting.


\begin{thebibliography}{99}
\bibitem{inverse}
A.~B\"armann, S.~Pokutta and O.~Schneider,
\href{https://proceedings.mlr.press/v70/barmann17a.html}{\emph{Emulating the expert: Inverse optimization through online learning}},
Proc. Mach. Learn. Res. \textbf{70} (2017), 400--410.
\bibitem{bs}
D.~Bertsimas and M.~Sim, \emph{The price of robustness},
Oper. Res. \textbf{52} (2004), 35--53. \doi{10.1287/opre.1030.0065}.
\bibitem{clrslean}
CLRS-Lean contributors, \href{https://tanktechnology.github.io/CLRS-Lean/CLRSLean/FourthEdition/Chapter_22/Section_22_4_Difference_Constraints/}{\emph{Difference constraints and shortest paths}},
CLRS-Lean, fourth edition, \S22.4, Theorem 22.9.
\bibitem{clrs}
T.~H.~Cormen, C.~E.~Leiserson, R.~L.~Rivest and C.~Stein,
\href{https://mitpress.mit.edu/9780262046305/introduction-to-algorithms/}{\emph{Introduction to Algorithms}},
4th ed., MIT Press, 2022.
\bibitem{span}
E.~D.~Demaine and C.~E.~Leiserson,
\href{https://ocw.mit.edu/courses/6-046j-introduction-to-algorithms-sma-5503-fall-2005/512c0e7956cecb119d5478dc30255901_lec18.pdf}{\emph{Shortest paths II}},
MIT 6.046J, Lecture 18, 2005.
\bibitem{switch}
W.~Fedus, B.~Zoph and N.~Shazeer, \emph{Switch Transformers: Scaling to
trillion parameter models with simple and efficient sparsity}, 2021.
\arxiv{2101.03961}.
\bibitem{feng}
S.~Feng, B.~Glavic and O.~Kennedy, \emph{Efficient approximation of
certain and possible answers for ranking and window queries over uncertain
data}, extended version, 2023. \arxiv{2302.08676}.
\bibitem{staver}
D.~Liang, J.~Zhang, R.~Li and H.~Yang,
\emph{StaVER: A probabilistic formulation for stable routing in
mixture-of-experts}, 2026. \arxiv{2612.31670}.
\bibitem{mega}
T.~Gale, D.~Narayanan, C.~Young and M.~Zaharia, \emph{MegaBlocks: Efficient
sparse training with mixture-of-experts}, 2022. \arxiv{2211.15841}.
\bibitem{gshard}
D.~Lepikhin et al., \emph{GShard: Scaling giant models with conditional
computation and automatic sharding}, 2020. \arxiv{2006.16668}.
\bibitem{dbm}
A.~Min\'e, \emph{A new numerical abstract domain based on
difference-bound matrices}, PADO II, 2001, 155--172.
\doi{10.1007/3-540-44978-7_10}.
\bibitem{probes}
mistrjirka, \href{https://huggingface.co/datasets/mistrjirka/Predicting-Experts-for-MOE-Suite/tree/110677e41b102126aa98f820cbf7b2190c35a3d6/data/router_probes}{\emph{Predicting Experts for MOE Suite}},
router probes, dataset revision \texttt{110677e41}.
\bibitem{lean}
L.~de Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming
language}, CADE 28, 2021, 625--635. \doi{10.1007/978-3-030-79876-5_37}.
\bibitem{onnx}
ONNX contributors, \href{https://onnx.ai/onnx/operators/onnx__TopK.html}{\emph{TopK}},
ONNX operator specification, version 11.
\bibitem{park}
H.~Park, G.~Lee, T.~Piao and T.-H.~Kim, \emph{Value-and-structure
alignment for routing-consistent quantization of mixture-of-experts models},
2026. \arxiv{2606.05688}.
\bibitem{metamoe}
Q.~Pham, B.~Wooding, L.~Nam, S.~Sasaki and T.~T.~Johnson,
\emph{MetaMoE: Formal verification of compositional robustness and
scalability of mixture-of-experts architecture}, Lecture Notes in
Computer Science, 2026, 167--190. \doi{10.1007/978-3-032-32357-6_8}.
\bibitem{afp}
C.~Rizkallah, \href{https://isa-afp.org/entries/ShortestPath.html}{\emph{An axiomatic characterization of the single-source shortest path problem}},
Archive of Formal Proofs, 2013.
\bibitem{shazeer}
N.~Shazeer et al., \emph{Outrageously large neural networks: The
sparsely-gated mixture-of-experts layer}, ICLR, 2017. \arxiv{1701.06538}.
\bibitem{tyagi}
K.~Tyagi,
\href{https://hexagonmath.org/2612.07272v1}{\emph{The infimum of the
top-$k$ Switch load-balancing loss}}, Hexagon 2612.07272v1, 2026.
\bibitem{bias}
L.~Wang, H.~Gao, C.~Zhao, X.~Sun and D.~Dai, \emph{Auxiliary-loss-free
load balancing strategy for mixture-of-experts}, 2024. \arxiv{2408.15664}.
\bibitem{certmoe}
Q.~Wang et al., \emph{CertMoE: Robustness certification for mixture-of-experts
LLMs via routing-aware smoothing}, 2026. \arxiv{2610.29395}.
\bibitem{dbmcheck}
S.~Wimmer and P.~Lammich, \href{https://isa-afp.org/entries/Difference_Bound_Matrices.html}{\emph{Difference bound matrices}},
Archive of Formal Proofs, 2024.
\bibitem{replicas}
Q.~Zhang, Q.~Chen and H.~Tan,
\href{https://github.com/KawhiQaQ/moe-routing-capacity/blob/023d0dc17b4338addd562840d83712e3d9cf1e63/manuscript/manuscript.pdf}{\emph{Capacity thresholds and replica allocation for correlated mixture-of-experts routing}},
manuscript and Lean development.
\end{thebibliography}
\end{document}